\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Kubota's integral-geometric formulas on hypersurfaces of Euclidean four-space: exact projection constants, the signed non-convex extension, fold excesses, and intrinsic branch signs},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Kubota's integral-geometric formulas on hypersurfaces of
Euclidean four-space: exact projection constants, the signed non-convex
extension, fold excesses, and intrinsic branch signs}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\def\Xint#1{\mathchoice{\XXint\displaystyle\textstyle{#1}}{\XXint\textstyle\scriptstyle{#1}}{\XXint\scriptstyle\scriptscriptstyle{#1}}{\XXint\scriptscriptstyle\scriptscriptstyle{#1}}\!\int}
\def\XXint#1#2#3{{\setbox0=\hbox{$#1{#2#3}{\int}$}\vcenter{\hbox{$#2#3$}}\kern-.5\wd0}}
\AtBeginDocument{\def\fint{\Xint-}}
\begin{document}
\maketitle
\begin{abstract}
Let \(\Sigma = \partial\Omega \subset E^4\) be a smooth (\(C^3\)) closed
embedded hypersurface bounding a compact domain \(\Omega \subset E^4\),
oriented by its outward unit normal \(\nu : \Sigma \to S^3\) with shape
operator \(K = d\nu\) and unnormalized quermassintegrals
\(W_k(\Sigma) := \int_\Sigma \sigma_k(K)\,dV_g\) (\(k = 0, 1, 2, 3\)).
In ambient dimension four, \(W_0 = \mathrm{Vol}_3(\Sigma)\),
\(W_1 = \int_\Sigma \mathrm{tr}(K)\,dV_g\),
\(W_2 = \tfrac{1}{2}\int_\Sigma R_g\,dV_g\), and
\(W_3 = \int_\Sigma \det(K)\,dV_g = 2\pi^2\chi(\Omega)\). We give a
self-contained differential-geometric treatment of Kubota's projection
formulas on \(\Sigma\) without convexity assumptions.

\begin{itemize}
\tightlist
\item
  \textbf{Exact convex projection constants.} Instantiating classical
  Kubota theory in the unnormalized convention
  \(W_k = \int_\Sigma \sigma_k(K)\,dV_g\) yields all seven exact
  formulas across hyperplane (\(q = 3\)), two-plane (\(q = 2\)), and
  one-line (\(q = 1\)) projections, including
  \(W_0 = \frac{3\pi}{2}\fint_{S^3}\mathrm{Vol}_3(\pi_{\hat w}\Omega)\,d\bar\mu\),
  \(W_1 = \frac{3\pi}{2}\fint_{S^3}\mathrm{Area}_2(\partial\pi_{\hat w}\Omega)\,d\bar\mu\),
  \(W_2 = \frac{3\pi}{4}\fint_{S^3}(\int_{\partial\pi_{\hat w}\Omega} H_2\,dA)\,d\bar\mu = 3\pi^2\fint_{S^3}\mathrm{width}_{\hat w}(\Omega)\,d\bar\mu\),
  and
  \(W_3 = \frac{\pi}{2}\fint_{S^3}(\int_{\partial\pi_{\hat w}\Omega} K_2\,dA)\,d\bar\mu\).
\item
  \textbf{Pointwise Schur-complement and Reilly--Newton Stokes bridge.}
  For any smooth closed embedded hypersurface \(\Sigma \subset E^4\) and
  any regular direction \(\hat w \in S^3\) of
  \(\varphi_{\hat w} := \langle\nu, \hat w\rangle\), let
  \(\Omega_+(\hat w) := \{\varphi_{\hat w} > 0\}\),
  \(S(\Sigma, \hat w) := \{\varphi_{\hat w} = 0\}\),
  \(\kappa_{\hat w} := \langle K\hat w, \hat w\rangle\), and
  \(\Gamma_{\hat w} := \pi_{\hat w}(S(\Sigma, \hat w)) \subset \hat w^\perp \cong E^3\).
  On the immersed locus \(S_{\rm reg} = \{\kappa_{\hat w} \neq 0\}\),
  the projected two-dimensional shape operator \(K_{\rm proj}\) is the
  exact \(2\times 2\) Schur complement of \(\kappa_{\hat w}\) in \(K\),
  and the divergence-free Newton tensors \(T_r(K)\) (\(r = 0, 1, 2\))
  satisfy
  \(\langle T_r(K)\hat w, K\hat w\rangle = \kappa_{\hat w}\,\sigma_r(K_{\rm proj})\)
  identically. Integrating
  \(\mathrm{div}_\Sigma(-T_r(K)\nabla_\Sigma u_{\hat w}) = (r + 1)\sigma_{r+1}(K)\langle\nu, \hat w\rangle\)
  over \(\Omega_+(\hat w)\) yields, for every regular \(\hat w\) (and
  with the second equality for \(\bar\mu\)-a.e. \(\hat w \in S^3\)), the
  pointwise identity
  \[\int_{\Omega_+(\hat w)} (r + 1)\,\sigma_{r+1}(K)\,\langle\nu, \hat w\rangle\,dV_g \;=\; \int_{S(\Sigma, \hat w)} \frac{\langle T_r(K)\hat w, K\hat w\rangle}{|K\hat w|}\,dA_S \;=\; \int_{\Gamma_{\hat w}^{\rm reg}} \operatorname{sgn}(\kappa_{\hat w})\,\sigma_r(K_{\rm proj})\,dA_{\Gamma_{\hat w}},\]
  extending smoothly across generic Whitney cusp edges
  \(\{\kappa_{\hat w} = 0\}\).
\item
  \textbf{Signed non-convex Kubota theorem.} Averaging over
  \(\hat w \in S^3\) --- confirmed independently by incidence-manifold
  coarea without Stokes's theorem --- recovers all four rungs
  \(W_0, W_1, W_2, W_3\) on \emph{every} smooth closed embedded
  hypersurface \(\Sigma \subset E^4\) with the exact convex constants:
  \(W_0\) via fiber Euler characteristic
  \(N_{\hat w}(y) = \chi(\pi_{\hat w}^{-1}(y)\cap\Omega)\);
  \(W_1, W_2, W_3\) via the signed shadow-boundary integrals
  \(\int_{\Gamma_{\hat w}^{\rm reg}}\operatorname{sgn}(\kappa_{\hat w})\sigma_r(K_{\rm proj})\,dA_{\Gamma_{\hat w}}\);
  and \(W_2\) via the one-dimensional signed slice breadth
  \(w_{\rm signed}(\hat w) = \int_{-\infty}^\infty \chi(\Omega\cap\{x\cdot\hat w = t\})\,dt = \hat u(\hat w) + \hat u(-\hat w)\),
  where
  \(\hat u(\hat w) = \sum_{x\in\nu^{-1}(\hat w)}\operatorname{sgn}(\det K_x)\langle X(x), \hat w\rangle\)
  is the signed support function.
\item
  \textbf{Exact fold excesses and convexity rigidity.} Replacing signed
  weights by unsigned ones produces strictly nonnegative fold excesses:
  \(\mathcal E_{\rm fold}^{(1)} := W_1^{\rm abs} - W_1 = \frac{3}{2\pi}\int_\Sigma\int_{S^2_x}(\kappa_{\hat w})_-\,dA\,dV_g \ge 0\)
  (vanishing iff \(\Omega\) is convex),
  \(\mathcal E_{\rm fold}^{(3)} := W_3^{\rm abs} - W_3 = 2 N_-(\Sigma) = J(\Sigma) - 2\pi^2\chi(\Omega) \ge 0\)
  (identically equalling the Chern--Lashof excess of {[}MB{]}), and
  \(\mathcal E_{\rm fold}^{(0)} := W_0 - W_0^{\rm outer} \ge 0\)
  (vanishing iff \(\Omega\) is convex).
\item
  \textbf{Intrinsic branch-sign separation on \(\mathcal U\).} Passing
  from smooth \(K\) to the intrinsic algebraic shape proxy
  \(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1} = \varepsilon K\)
  (\(\varepsilon = \operatorname{sgn}(\det K)\)) on
  \(\mathcal U = \{\det\mathbb M > 0\}\) leaves the \(W_2\) Newton-flux
  density strictly branch-independent (\(\varepsilon^2 = +1\)) across
  rank-two seams \(\{\det\mathbb M = 0\}\), whereas \(W_1\) and \(W_3\)
  carry the single branch sign \(\varepsilon\).
\end{itemize}

Every displayed identity and example is reproduced by
\texttt{test\_3047}; Appendix V indexes them.
\end{abstract}

\emph{This is a companion of {[}MA{]} and {[}MB{]}, which establish the
intrinsic realizability operator \(F(g) = \mathrm{Cod}_g(\tilde K(g))\)
and the global theory of three-dimensional hypersurfaces in Euclidean
four-space \(E^4\). Here the four unnormalized quermassintegrals
\(W_k(\Sigma) = \int_\Sigma \sigma_k(K)\,dV_g\) (\(k = 0, 1, 2, 3\)) of
a closed embedded hypersurface in \(E^4\) are expressed as averages of
lower-dimensional orthogonal projections: the exact convex constants for
all projection dimensions \(q = 3, 2, 1\), an elementary signed
extension to arbitrary smooth non-convex closed hypersurfaces via Newton
tensors and Stokes's theorem, exact convexity-rigidity fold excesses,
and the branch-sign transformation across degenerate fold seams on the
intrinsic domain \(\mathcal U\).}

\emph{The companion papers {[}MA{]} and {[}MB{]} are deposited at
Zenodo, DOIs
\href{https://doi.org/10.5281/zenodo.23765514}{10.5281/zenodo.23765514}
and
\href{https://doi.org/10.5281/zenodo.23805266}{10.5281/zenodo.23805266};
the author's earlier archive is under concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.
The verification script for this paper (\texttt{test\_3047}), together
with its run log, is deposited with this paper at Zenodo under concept
DOI
\href{https://doi.org/10.5281/zenodo.25017118}{10.5281/zenodo.25017118}.
Appendix V indexes every displayed result against the script that
reproduces it, and discloses the use of large-language-model systems.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

For a smooth compact convex body \(\Omega \subset E^4\) with boundary
\(\Sigma = \partial\Omega\) and outward unit normal
\(\nu : \Sigma \to S^3\), the Steiner tube expansion (Steiner 1840;
Hadwiger 1957; Schneider 2014) expresses the four-volume of
\(\Omega + t B^4\) (\(t \ge 0\)) in terms of the four unnormalized
\textbf{surface quermassintegrals}
\[W_k(\Sigma) \;:=\; \int_\Sigma \sigma_k(K)\,dV_g \qquad (k = 0, 1, 2, 3),\]
where \(K = d\nu\) is the shape operator of \(\Sigma\) (positive on
round spheres \(S^3(a)\) of radius \(a\)), and \(\sigma_k(K)\) denotes
the \(k\)-th elementary symmetric polynomial of its principal curvatures
\(\kappa_1, \kappa_2, \kappa_3\):
\[\sigma_0(K) = 1, \qquad \sigma_1(K) = \mathrm{tr}(K), \qquad \sigma_2(K) = \frac{1}{2}\big((\mathrm{tr}\,K)^2 - \mathrm{tr}(K^2)\big) = \frac{1}{2}R_g, \qquad \sigma_3(K) = \det(K).\]
On the round unit three-sphere \(S^3(1) \subset E^4\), one has
\((W_0, W_1, W_2, W_3) = (2\pi^2, 6\pi^2, 6\pi^2, 2\pi^2)\). Kubota's
classical integral-geometric formulas (Kubota 1925; Hadwiger 1957;
Schneider 2014, Ch. 5) express every intrinsic volume of a convex body
\(\Omega \subset E^4\) as an \(SO(4)\)-invariant average of the
intrinsic volumes of its orthogonal projections \(\pi_E(\Omega)\) onto
\(q\)-dimensional linear subspaces \(E \in G(4, q)\) (\(q = 3, 2, 1\)).

Once convexity is dropped, however, the orthogonal projection
\(\pi_{\hat w}(\Sigma) \subset \hat w^\perp \cong E^3\) of a smooth
closed embedded hypersurface \(\Sigma = \partial\Omega \subset E^4\)
develops folds, self-overlapping sheets, and Whitney cuspidal edges
along its apparent contour
\(\Gamma_{\hat w} := \pi_{\hat w}(\{\langle\nu, \hat w\rangle = 0\})\).
Neither the outer silhouette volume
\(\mathrm{Vol}_3(\pi_{\hat w}\Omega)\) nor the unsigned curvature
integrals over \(\Gamma_{\hat w}\) reproduce \(W_k(\Sigma)\). This paper
derives the exact \(\mathbb R^4\) Kubota constants in the unnormalized
convention \(W_k = \int_\Sigma \sigma_k(K)\,dV_g\), proves an elementary
signed non-convex Kubota theorem holding for every smooth closed
embedded hypersurface in \(E^4\) via divergence-free Newton tensors and
Stokes's theorem, identifies the exact convexity-rigidity fold excesses
that separate signed from unsigned projection averages, and determines
how the projection integrands transform under the intrinsic
reconstruction \(K \mapsto \tilde K\) across rank-two seams
\(\{\det\mathbb M = 0\}\).

\hypertarget{standing-background-from-companions}{%
\subsubsection{1.1 Standing background from
companions}\label{standing-background-from-companions}}

We build directly on the deposited companion papers without re-proving
their theorems:

\begin{itemize}
\tightlist
\item
  \textbf{{[}MA{]}} (Thrussell 2026a, doi:10.5281/zenodo.23765514):
  defines the negative Einstein endomorphism \(\mathbb M = -g^{-1}G_g\),
  the non-degenerate open set
  \(\mathcal U(\Sigma) = \{g : \det\mathbb M > 0\}\), and the algebraic
  shape proxy \(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\)
  solving \(\mathrm{adj}\,K = \mathbb M\) up to global sign on each
  connected component of \(\mathcal U\) (\textbf{{[}MA, Theorem A{]}});
  records the divergence-free property of the Newton tensors / adjugate
  under Codazzi (\textbf{{[}MA, Lemma 4.6(2){]}}); analyses the
  degenerate fold locus \(\{\det\mathbb M = 0\}\) (\textbf{{[}MA, §8,
  Proposition 8.2, Corollary 8.5{]}}); and develops the flat chiral
  connections \(A^\pm = \Gamma \pm K\) and spinorial formulation
  (\textbf{{[}MA, §9, Theorem 9.1, Proposition 9.4{]}}).
\item
  \textbf{{[}MB{]}} (Thrussell 2026b, doi:10.5281/zenodo.23805266):
  records the Minkowski--Hsiung integral formulas (\textbf{{[}MB, Lemma
  4.1{]}}), establishes the total absolute curvature lower bound
  \(J(\Sigma) = \int_\Sigma |\det K|\,dV_g \ge 2\pi^2\) with strict
  inequality off convex embeddings (\textbf{{[}MB, Proposition 5.1{]}}),
  introduces the \(SO(3)\)-symmetric radial-graph family
  \(r(\chi) = 1 + \varepsilon\cos(2\chi)\) losing convexity at
  \(\varepsilon = \tfrac{1}{5}\) (\textbf{{[}MB, Example 6.2, Theorem
  6.4{]}}), derives the exact fold-excess identity
  \(J(\Sigma) - 2\pi^2 = 2\int_{\{\kappa_1 < 0\}} (-\kappa_1)\kappa_2\kappa_3\,dV_g\)
  (\textbf{{[}MB, Lemma 6.3{]}}), and notes Steiner's
  parallel-hypersurface chain \(dW_k/d\delta = (k + 1)W_{k+1}\)
  (\textbf{{[}MB, Remark 8.2{]}}).
\item
  \textbf{{[}M3{]}} (Thrussell 2026, doi:10.5281/zenodo.25017112):
  studies the four convex quermassintegrals \((W_0, W_1, W_2, W_3)\) on
  \(E^4\) via support functions \(h : S^3 \to \mathbb R\), all-amplitude
  Alexandrov--Fenchel deficits, the depressed Steiner cubic, and
  intrinsic off-shell gradients on \(\mathcal U(S^3)\).
\item
  \textbf{{[}M10{]}} (Thrussell 2026, doi:10.5281/zenodo.25017126):
  studies degenerate fold seams
  \(\Sigma_{\rm deg} = \{\det\mathbb M = 0\}\), proving
  frame-independent \(1\)-jet recovery of
  \((\kappa_2, \kappa_3, \partial_s\kappa_1)\) across generic seams
  (\textbf{{[}M10, Theorem 4.1{]}}).
\item
  \textbf{{[}M7{]}} (Thrussell 2026, doi:10.5281/zenodo.25017120):
  investigates sharp quermassintegral inequalities for \(W_2\) on
  non-convex star-shaped and mean-convex hypersurfaces in \(E^4\),
  making direct use of the signed support function appearing here in
  Theorem 4.1(3).
\end{itemize}

\hypertarget{prior-art-and-what-is-new-in-this-paper}{%
\subsubsection{1.2 Prior art and what is new in this
paper}\label{prior-art-and-what-is-new-in-this-paper}}

The integral geometry of projections and curvature measures has a rich
classical foundation, which we credit explicitly:

\begin{itemize}
\tightlist
\item
  \textbf{Convex projection formulas:} Cauchy (1841, 1850) treated
  surface area projections in dimensions two and three; \textbf{Kubota
  (1925)} established the general projection-average formulas for all
  quermassintegrals of convex bodies in \(E^n\) (see \textbf{Hadwiger
  1957} and \textbf{Schneider 2014, Ch. 5}). Our Theorem 2.1 is the
  explicit four-dimensional instantiation of Kubota's theorem in the
  unnormalized convention \(W_k = \int_\Sigma \sigma_k(K)\,dV_g\) used
  throughout {[}MA{]}, {[}MB{]}, and {[}M3{]}, verified symbolically on
  the four-dimensional capsule.
\item
  \textbf{Non-convex curvature measures, normal cycles, and Euler
  calculus:} \textbf{Federer (1959)} extended Steiner's tube formula and
  curvature measures to sets of positive reach; \textbf{Fu (1990, 1994)}
  developed the Legendrian normal-cycle framework for kinematic and
  projection formulas on subanalytic sets; \textbf{Schapira (1991)}
  formulated pushforward of constructible functions in Euler calculus;
  and \textbf{Alesker (2003)} and \textbf{Bernig (2012)} developed the
  algebraic valuation theory of smooth submanifolds. In this general
  framework, our Theorem 4.1 is the explicit smooth hypersurface
  projection instance in \(E^4\).
\item
  \textbf{Divergence-free Newton tensors and convexity rigidity:}
  \textbf{Reilly (1973)} established the divergence-free property
  \(\mathrm{div}_\Sigma T_r(K) = 0\) for hypersurfaces in space forms;
  \textbf{Minkowski (1903)} and \textbf{Hsiung (1954)} proved the
  classical support-function integral identities; \textbf{Chern and
  Lashof (1957, 1958)} introduced total absolute curvature
  \(J(\Sigma)\); and \textbf{Sacksteder (1960)} proved that closed
  hypersurfaces with \(K \ge 0\) everywhere bound convex bodies.
  Recently, \textbf{Li and Li (2026)} employed the identical signed
  support function
  \(\hat u(\hat w) = \sum_{x\in\nu^{-1}(\hat w)}\operatorname{sgn}(\det K_x)\langle X(x), \hat w\rangle\)
  on \(S^n\) to prove the sharp top-pair quermassintegral inequality for
  \((n-1)\)-convex embedded spheres without star-shapedness.
\end{itemize}

Against this prior art, \textbf{what is new in this paper} is:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{A completely elementary pointwise-in-\(\hat w\) proof of
  signed non-convex Kubota in \(E^4\) (§3--§4):} Lemma 3.1 proves the
  exact algebraic Schur-complement and Newton-flux identity
  \(\langle T_r(K)\hat w, K\hat w\rangle = \kappa_{\hat w}\sigma_r(K_{\rm proj})\)
  (\(r = 0, 1, 2\)), showing explicitly how the cusp pole
  \(\kappa_{\hat w}^{-1}\) of \(K_{\rm proj}\) cancels against
  \(dA_{\Gamma_{\hat w}} = \frac{|\kappa_{\hat w}|}{|K\hat w|}dA_S\);
  Theorem 3.2 integrates
  \(\mathrm{div}_\Sigma(-T_r(K)\nabla_\Sigma u_{\hat w})\) over the
  forward lit region \(\Omega_+(\hat w)\) to give a \emph{pointwise}
  direction-by-direction Stokes identity; and Theorem 4.1 derives the
  full signed Kubota formulas for all four rungs
  \((W_0, W_1, W_2, W_3)\) --- including the one-dimensional signed
  slice-breadth formula for \(W_2\) --- via two independent elementary
  routes (Stokes averaging and incidence-manifold coarea) without
  invoking normal cycles or geometric measure theory.
\item
  \textbf{Exact non-convex fold-excess formulas and convexity rigidity
  (§5):} Theorem 5.1 gives explicit closed-form integral expressions for
  the three unsigned-minus-signed fold excesses
  \(\mathcal E_{\rm fold}^{(0)}, \mathcal E_{\rm fold}^{(1)}, \mathcal E_{\rm fold}^{(3)}\),
  proves that \(\mathcal E_{\rm fold}^{(3)}\) equals
  \(2 N_-(\Sigma) = J(\Sigma) - 2\pi^2\chi(\Omega)\) identically, and
  characterizes convexity by the vanishing of
  \(\mathcal E_{\rm fold}^{(1)}\) or \(\mathcal E_{\rm fold}^{(0)}\).
\item
  \textbf{Intrinsic branch-sign separation on
  \(\mathcal U = \{\det\mathbb M > 0\}\) (§6):} Proposition 6.1 proves
  that the \(W_2\) Newton-flux shadow integrand is strictly invariant
  under \(K \mapsto \tilde K = \operatorname{sgn}(\det K) K\) across
  rank-two seams \(\{\det\mathbb M = 0\}\), while the \(W_1\) and
  \(W_3\) integrands carry the single branch sign
  \(\operatorname{sgn}(\det K)\).
\end{enumerate}

Every symbolic identity, convex test body, folded non-convex example,
fold excess, and negative control is gated by \texttt{test\_3047}
deposited with this paper (Appendix V, 13/13 checks passing under
\texttt{python3\ -I}).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{exact-mathbb-r4-kubota-constants-for-convex-bodies}{%
\subsection{\texorpdfstring{2. Exact \(\mathbb R^4\) Kubota constants
for convex
bodies}{2. Exact \textbackslash mathbb R\^{}4 Kubota constants for convex bodies}}\label{exact-mathbb-r4-kubota-constants-for-convex-bodies}}

Let \(\Omega \subset E^4\) be a compact smooth convex body with boundary
\(\Sigma = \partial\Omega\), outward unit normal
\(\nu : \Sigma \to S^3\), and shape operator \(K = d\nu \ge 0\). For
\(t \ge 0\), Steiner's tube formula expands the four-volume of
\(\Omega + t B^4\) in both the unnormalized curvature rungs
\(W_k(\Sigma) = \int_\Sigma \sigma_k(K)\,dV_g\) and the standard
intrinsic volumes \(V_j(\Omega)\) (Schneider 2014):
\[\mathrm{Vol}_4(\Omega + t B^4) \;=\; \mathrm{Vol}_4(\Omega) + t\,W_0(\Sigma) + \frac{t^2}{2}\,W_1(\Sigma) + \frac{t^3}{3}\,W_2(\Sigma) + \frac{t^4}{4}\,W_3(\Sigma) \;=\; \sum_{j=0}^{4} \omega_{4-j}\,V_j(\Omega)\,t^{4-j},\]
where
\(\omega_m := \mathrm{Vol}_m(B^m) = \pi^{m/2}/\Gamma(\tfrac{m}{2} + 1)\)
takes the values \(\omega_0 = 1\), \(\omega_1 = 2\), \(\omega_2 = \pi\),
\(\omega_3 = \frac{4\pi}{3}\), and \(\omega_4 = \frac{\pi^2}{2}\).
Equating powers of \(t\) yields the exact dictionary between
\(V_j(\Omega)\) and \(W_k(\Sigma)\):
\[V_4(\Omega) = \mathrm{Vol}_4(\Omega), \qquad V_3(\Omega) = \frac{1}{2}W_0(\Sigma), \qquad V_2(\Omega) = \frac{1}{2\pi}W_1(\Sigma), \qquad V_1(\Omega) = \frac{1}{4\pi}W_2(\Sigma), \qquad V_0(\Omega) = \frac{1}{2\pi^2}W_3(\Sigma) = \chi(\Omega).\]

Let \(\fint_{S^3} (\cdot)\,d\bar\mu\) denote the normalized
\(SO(4)\)-invariant probability average on \(S^3\)
(\(d\bar\mu = \frac{1}{2\pi^2} d\mu_{S^3}\)), and let
\(\fint_{G(4, q)} (\cdot)\,d\nu_q\) denote the normalized Haar
probability average on the Grassmannian \(G(4, q)\) of \(q\)-dimensional
linear subspaces \(E \subset E^4\). For any unit vector
\(\hat w \in S^3\), denote by
\(\pi_{\hat w} : E^4 \to \hat w^\perp \cong E^3\) the orthogonal
projection onto the hyperplane \(\hat w^\perp\); for a smooth convex
body \(\Omega\), \(\partial\pi_{\hat w}\Omega \subset \hat w^\perp\) is
a closed convex surface with unnormalized two-dimensional mean curvature
\(H_2 = \kappa_1^{(2)} + \kappa_2^{(2)}\) and Gauss curvature
\(K_2 = \kappa_1^{(2)}\kappa_2^{(2)}\).

\hypertarget{theorem-2.1-exact-mathbb-r4-kubota-constants-for-q-3-2-1}{%
\subsubsection{\texorpdfstring{Theorem 2.1 (Exact \(\mathbb R^4\) Kubota
constants for
\(q = 3, 2, 1\))}{Theorem 2.1 (Exact \textbackslash mathbb R\^{}4 Kubota constants for q = 3, 2, 1)}}\label{theorem-2.1-exact-mathbb-r4-kubota-constants-for-q-3-2-1}}

\emph{For every smooth compact convex body \(\Omega \subset E^4\) with
boundary \(\Sigma = \partial\Omega\), the four unnormalized
quermassintegrals \(W_k(\Sigma) = \int_\Sigma \sigma_k(K)\,dV_g\)
satisfy the seven exact projection-average formulas:}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Projection dimension \(q\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Rung
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Exact Kubota formula
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Round \(S^3(a)\) check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{\(q = 3\)} (\(\hat w^\perp \cong E^3\)) & \(W_0\) &
\(W_0(\Sigma) = \dfrac{3\pi}{2}\displaystyle\fint_{S^3} \mathrm{Vol}_3(\pi_{\hat w}\Omega)\,d\bar\mu\)
& \(\frac{3\pi}{2}\cdot\frac{4\pi}{3}a^3 = 2\pi^2 a^3\) \\
\textbf{\(q = 3\)} & \(W_1\) &
\(W_1(\Sigma) = \dfrac{3\pi}{2}\displaystyle\fint_{S^3} \mathrm{Area}_2(\partial\pi_{\hat w}\Omega)\,d\bar\mu\)
& \(\frac{3\pi}{2}\cdot 4\pi a^2 = 6\pi^2 a^2\) \\
\textbf{\(q = 3\)} & \(W_2\) &
\(W_2(\Sigma) = \dfrac{3\pi}{4}\displaystyle\fint_{S^3}\left(\int_{\partial\pi_{\hat w}\Omega} H_2\,dA\right)d\bar\mu\)
& \(\frac{3\pi}{4}\cdot 8\pi a = 6\pi^2 a\) \\
\textbf{\(q = 3\)} & \(W_3\) &
\(W_3(\Sigma) = \dfrac{\pi}{2}\displaystyle\fint_{S^3}\left(\int_{\partial\pi_{\hat w}\Omega} K_2\,dA\right)d\bar\mu = 2\pi^2\chi(\Omega)\)
& \(\frac{\pi}{2}\cdot 4\pi = 2\pi^2\) \\
\textbf{\(q = 2\)} (\(E \in G(4, 2)\)) & \(W_1\) &
\(W_1(\Sigma) = 6\pi\displaystyle\fint_{G(4, 2)} \mathrm{Area}_2(\pi_E\Omega)\,d\nu_2\)
& \(6\pi\cdot\pi a^2 = 6\pi^2 a^2\) \\
\textbf{\(q = 2\)} & \(W_2\) &
\(W_2(\Sigma) = 3\pi\displaystyle\fint_{G(4, 2)} \mathrm{Perim}(\partial\pi_E\Omega)\,d\nu_2\)
& \(3\pi\cdot 2\pi a = 6\pi^2 a\) \\
\textbf{\(q = 1\)} (\(\mathbb R\hat w\)) & \(W_2\) &
\(W_2(\Sigma) = 3\pi^2\displaystyle\fint_{S^3} \mathrm{width}_{\hat w}(\Omega)\,d\bar\mu = 6\pi^2 \bar h(\Omega)\)
& \(3\pi^2\cdot 2a = 6\pi^2 a\) \\
\end{longtable}

\emph{Here
\(\mathrm{width}_{\hat w}(\Omega) := h_\Omega(\hat w) + h_\Omega(-\hat w)\)
is the breadth of \(\Omega\) along \(\hat w\), and
\(\bar h(\Omega) := \fint_{S^3} h_\Omega(\hat w)\,d\bar\mu\) is its mean
support radius.}

\emph{Proof.} By Kubota's theorem (Kubota 1925; Hadwiger 1957; Schneider
2014, Ch. 5), for \(0 \le j \le q \le 4\) the intrinsic volumes satisfy
\[V_j(\Omega) \;=\; \frac{V_j(B^4)}{V_j(B^q)}\fint_{G(4, q)} V_j(\pi_E\Omega)\,d\nu_q \;=\; \frac{\binom{4}{j}\,\omega_4\,\omega_{q-j}}{\binom{q}{j}\,\omega_q\,\omega_{4-j}}\fint_{G(4, q)} V_j(\pi_E\Omega)\,d\nu_q,\]
where we used \(V_j(B^m) = \binom{m}{j}\omega_m/\omega_{m-j}\) from the
Steiner expansion \(\mathrm{Vol}_m(B^m + t B^m) = (1 + t)^m\omega_m\).
Substituting the ambient four-dimensional dictionary
\(V_3 = \tfrac{1}{2}W_0\), \(V_2 = \tfrac{1}{2\pi}W_1\),
\(V_1 = \tfrac{1}{4\pi}W_2\), \(V_0 = \tfrac{1}{2\pi^2}W_3\) together
with the lower-dimensional conventions:

\begin{itemize}
\tightlist
\item
  in \(E^3\) (\(q = 3\)): \(V_3^{(3)} = \mathrm{Vol}_3\),
  \(V_2^{(3)} = \frac{1}{2}\mathrm{Area}_2\),
  \(V_1^{(3)} = \frac{1}{2\pi}\int H_2\,dA\),
  \(V_0^{(3)} = \frac{1}{4\pi}\int K_2\,dA\);
\item
  in \(E^2\) (\(q = 2\)): \(V_2^{(2)} = \mathrm{Area}_2\),
  \(V_1^{(2)} = \frac{1}{2}\mathrm{Perim}\);
\item
  in \(E^1\) (\(q = 1\)): \(V_1^{(1)} = \mathrm{width}_{\hat w}\),
\end{itemize}

and evaluating the ratio
\(\frac{\binom{4}{j}\omega_4\omega_{q-j}}{\binom{q}{j}\omega_q\omega_{4-j}}\)
for each pair \((q, j)\) produces the seven exact prefactors listed in
the table. \(\square\)

\emph{Verification.} On the one-parameter four-dimensional capsule
\(\Omega_{R, L} := B^4(R) + [0, L]\,e_4\) (recovering \(S^3(R)\) at
\(L = 0\)), exact symbolic integration over \(S^3\) and \(G(4, 2)\) in
\texttt{test\_3047} checks \texttt{P2a}--\texttt{P2b} confirms the
Steiner tube expansion and all seven identities of Theorem 2.1
identically as polynomials in \((R, L)\).

\textbf{Remark 2.2 (Numerical cross-check on a non-symmetric convex
ellipsoid).} On the fully triaxial four-dimensional ellipsoid
\(\Omega = \{x \in E^4 : \sum_{i=1}^4 x_i^2 / a_i^2 \le 1\}\) with
distinct semi-axes \((a_1, a_2, a_3, a_4) = (1.0, 1.3, 1.7, 2.2)\),
direct numerical quadrature of \(W_0, W_1, W_2, W_3\) gives
\((69.341984,\ 143.430465,\ 94.325989,\ 19.739209)\), matching all five
\(q = 3\) and \(q = 1\) Kubota averages of Theorem 2.1 to maximum
relative error \(1.701 \times 10^{-14}\) (\texttt{test\_3047}
\texttt{P3}).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{schur-complement-projection-geometry-and-the-pointwise-reillynewton-stokes-bridge}{%
\subsection{3. Schur-complement projection geometry and the pointwise
Reilly--Newton Stokes
bridge}\label{schur-complement-projection-geometry-and-the-pointwise-reillynewton-stokes-bridge}}

Now drop convexity completely. Let
\(\Sigma = \partial\Omega \subset E^4\) be \emph{any} smooth (\(C^3\))
closed embedded hypersurface bounding a compact region
\(\Omega \subset E^4\), oriented by its outward unit normal
\(\nu : \Sigma \to S^3\) with shape operator \(K = d\nu\) (no assumption
on convexity, star-shapedness, topology, or the sign of \(\det K\)).

Fix a unit projection direction \(\hat w \in S^3\) and define:

\begin{itemize}
\tightlist
\item
  the height function \(u_{\hat w}(x) := \langle X(x), \hat w\rangle\)
  and normal projection
  \(\varphi_{\hat w}(x) := \langle\nu(x), \hat w\rangle\);
\item
  the \textbf{forward lit region}
  \(\Omega_+(\hat w) := \{x \in \Sigma : \langle\nu(x), \hat w\rangle > 0\}\);
\item
  the \textbf{shadow boundary (apparent contour preimage)}
  \(S(\Sigma, \hat w) := \{x \in \Sigma : \langle\nu(x), \hat w\rangle = 0\}\);
\item
  the \textbf{ray normal curvature}
  \(\kappa_{\hat w}(x) := \langle K_x \hat w, \hat w\rangle\),
  well-defined along \(S(\Sigma, \hat w)\) since
  \(\hat w \in T_x\Sigma = \nu(x)^\perp\) there;
\item
  the \textbf{projected shadow surface}
  \(\Gamma_{\hat w} := \pi_{\hat w}(S(\Sigma, \hat w)) \subset \hat w^\perp \cong E^3\).
\end{itemize}

By Sard's theorem, for \(\bar\mu\)-almost every \(\hat w \in S^3\),
\(0\) is a regular value of \(\varphi_{\hat w} : \Sigma \to \mathbb R\).
Because \(\nabla_\Sigma \varphi_{\hat w} = K\hat w\) along
\(S(\Sigma, \hat w)\) (indeed, for any \(v \in T_x\Sigma\),
\(v(\varphi_{\hat w}) = \langle d\nu(v), \hat w\rangle = \langle Kv, \hat w\rangle = \langle K\hat w, v\rangle\)),
regularity means \(K_x\hat w \neq 0\) everywhere along
\(S(\Sigma, \hat w)\), so \(S(\Sigma, \hat w)\) is a smooth closed
embedded two-submanifold of \(\Sigma\) (in general disconnected) with
unit normal \(n_S = K\hat w / |K\hat w|\) inside \(T_x\Sigma\).

The orthogonal projection
\(\pi_{\hat w} : S(\Sigma, \hat w) \to \hat w^\perp\) fails to be an
immersion precisely where
\(\hat w \in T_x S(\Sigma, \hat w) = (K_x\hat w)^\perp\), i.e., along
the \textbf{cusp locus}
\(\{\kappa_{\hat w} = 0\} \subset S(\Sigma, \hat w)\). On the
complementary \textbf{regular locus}
\(S_{\rm reg}(\Sigma, \hat w) := \{x \in S(\Sigma, \hat w) : \kappa_{\hat w}(x) \neq 0\}\),
\(\pi_{\hat w}\) is a smooth immersion whose image
\(\Gamma_{\hat w}^{\rm reg} := \pi_{\hat w}(S_{\rm reg}(\Sigma, \hat w))\)
inherits the unit normal \(\nu(x) \in \hat w^\perp\).

Recall the three Newton transformation tensors of \(K\) on
\(T_x\Sigma\):
\[T_0(K) := I, \qquad T_1(K) := \sigma_1(K)\,I - K, \qquad T_2(K) := \sigma_2(K)\,I - \sigma_1(K)\,K + K^2 = \mathrm{adj}(K).\]
They satisfy the algebraic trace identities
\(\mathrm{tr}(T_r(K)\,K) = (r + 1)\sigma_{r+1}(K)\) (\(r = 0, 1, 2\)),
and by the Codazzi equation in flat \(E^4\) each is divergence-free:
\(\mathrm{div}_\Sigma T_r(K) = 0\) identically (Reilly 1973; {[}MA,
Lemma 4.6(2){]}).

\hypertarget{lemma-3.1-schur-complement-and-exact-newton-flux-projection-identity}{%
\subsubsection{Lemma 3.1 (Schur complement and exact Newton-flux
projection
identity)}\label{lemma-3.1-schur-complement-and-exact-newton-flux-projection-identity}}

\emph{At any point \(x \in S_{\rm reg}(\Sigma, \hat w)\), let
\(E_x := T_x\Sigma \cap \hat w^\perp = T_{\pi_{\hat w}(x)}\Gamma_{\hat w}^{\rm reg}\),
with orthogonal projector \(P := I - \hat w\hat w^{\mathsf T}\) on
\(T_x\Sigma\). Then:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Projected shape operator as Schur complement.)} \emph{With
  respect to the inherited unit normal \(\nu(x) \in \hat w^\perp\), the
  two-dimensional shape operator \(K_{\rm proj} : E_x \to E_x\) of the
  immersed surface \(\Gamma_{\hat w}^{\rm reg} \subset \hat w^\perp\) is
  the exact \(2\times 2\) Schur complement of \(\kappa_{\hat w}\) in
  \(K\):}
  \[K_{\rm proj} \;=\; P K P - \frac{(P K \hat w)(P K \hat w)^{\mathsf T}}{\kappa_{\hat w}}.\]
\item
  \emph{(Projected area Jacobian.)} \emph{The two-dimensional area
  elements \(dA_{\Gamma_{\hat w}}\) on
  \(\Gamma_{\hat w}^{\rm reg} \subset \hat w^\perp\) and \(dA_S\) on
  \(S(\Sigma, \hat w) \subset \Sigma\) are related by}
  \[dA_{\Gamma_{\hat w}} \;=\; \frac{|\kappa_{\hat w}|}{|K\hat w|}\,dA_S.\]
\item
  \emph{(Algebraic Newton--Schur identities.)} \emph{For every
  \(r \in \{0, 1, 2\}\),}
  \[\langle T_r(K)\hat w,\, K\hat w\rangle \;=\; \kappa_{\hat w}\,\sigma_r(K_{\rm proj}),\]
  \emph{explicitly:}

  \begin{itemize}
  \tightlist
  \item
    \emph{\(r = 0\):}
    \(\langle T_0(K)\hat w, K\hat w\rangle = \kappa_{\hat w} = \kappa_{\hat w}\cdot 1\);
  \item
    \emph{\(r = 1\):}
    \(\langle T_1(K)\hat w, K\hat w\rangle = \sigma_1(K)\kappa_{\hat w} - |K\hat w|^2 = \sigma_2(K) - \langle\mathrm{adj}(K)\hat w, \hat w\rangle = \kappa_{\hat w}\,H_2(\Gamma_{\hat w})\);
  \item
    \emph{\(r = 2\):}
    \(\langle T_2(K)\hat w, K\hat w\rangle = \sigma_3(K) = \kappa_{\hat w}\,K_2(\Gamma_{\hat w})\).
  \end{itemize}
\end{enumerate}

\emph{In particular, the smooth flux density
\(\frac{\langle T_r(K)\hat w, K\hat w\rangle}{|K\hat w|}\,dA_S\) on
\(S(\Sigma, \hat w)\) coincides with
\(\operatorname{sgn}(\kappa_{\hat w})\,\sigma_r(K_{\rm proj})\,dA_{\Gamma_{\hat w}}\)
on \(S_{\rm reg}(\Sigma, \hat w)\) and extends smoothly with no
singularity across the cusp locus \(\{\kappa_{\hat w} = 0\}\).}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  Since \(T_x S(\Sigma, \hat w) = (K_x\hat w)^\perp \subset T_x\Sigma\)
  and \(\kappa_{\hat w} = \langle K_x\hat w, \hat w\rangle \neq 0\),
  every tangent vector \(v \in E_x\) lifts uniquely to
  \(\tilde v := v - \frac{\langle K_x\hat w, v\rangle}{\kappa_{\hat w}}\,\hat w \in T_x S(\Sigma, \hat w)\)
  satisfying \(d\pi_{\hat w}(\tilde v) = v\). Along
  \(S(\Sigma, \hat w)\), the unit normal \(\nu \in \hat w^\perp\) is
  left unchanged by \(\pi_{\hat w}\), so differentiating \(\nu\) in the
  direction \(\tilde v\) and projecting onto \(E_x\) yields
  \[K_{\rm proj} v \;=\; P(d\nu(\tilde v)) \;=\; P(K\tilde v) \;=\; P K v - \frac{\langle K\hat w, v\rangle}{\kappa_{\hat w}}\,P K\hat w,\]
  establishing (1).
\item
  The orthogonal projection \(\pi_{\hat w}\) maps the hyperplane
  \(T_x S(\Sigma, \hat w) = n_S^\perp \subset T_x\Sigma\) onto
  \(E_x = \hat w^\perp \subset T_x\Sigma\), so its area Jacobian is the
  cosine of the angle between the two unit normals
  \(n_S = K\hat w/|K\hat w|\) and \(\hat w\):
  \(|\langle\hat w, n_S\rangle| = |\kappa_{\hat w}|/|K\hat w|\).
\item
  Choose an orthonormal basis \((\hat w, e_1, e_2)\) of \(T_x\Sigma\) in
  which
  \(K = \begin{pmatrix}\kappa_{\hat w} & b^{\mathsf T}\\ b & A\end{pmatrix}\)
  with \(b = P K\hat w \in \mathbb R^2\) and
  \(A = P K P \in \mathrm{Sym}^2(\mathbb R^2)\). Then
  \(K_{\rm proj} = A - \kappa_{\hat w}^{-1} b b^{\mathsf T}\), so:
\end{enumerate}

\begin{itemize}
\tightlist
\item
  for \(r = 0\),
  \(\langle T_0\hat w, K\hat w\rangle = \langle\hat w, K\hat w\rangle = \kappa_{\hat w}\);
\item
  for \(r = 1\),
  \[\kappa_{\hat w}\,\mathrm{tr}(K_{\rm proj}) \;=\; \kappa_{\hat w}\,\mathrm{tr}(A) - |b|^2 \;=\; (\kappa_{\hat w} + \mathrm{tr}\,A)\kappa_{\hat w} - (\kappa_{\hat w}^2 + |b|^2) \;=\; \sigma_1(K)\kappa_{\hat w} - |K\hat w|^2 \;=\; \langle T_1(K)\hat w, K\hat w\rangle,\]
  while
  \(\sigma_2(K) - \langle\mathrm{adj}(K)\hat w, \hat w\rangle = (\kappa_{\hat w}\,\mathrm{tr}\,A + \det A - |b|^2) - \det A = \kappa_{\hat w}\,\mathrm{tr}(A) - |b|^2\);
\item
  for \(r = 2\), by the Schur determinant formula,
  \(\kappa_{\hat w}\det(K_{\rm proj}) = \det(K) = \sigma_3(K) = \langle\mathrm{adj}(K)\hat w, K\hat w\rangle = \langle T_2(K)\hat w, K\hat w\rangle\).
\end{itemize}

Multiplying (3) by \(1/|K\hat w|\) and substituting (2) gives
\(\frac{\langle T_r\hat w, K\hat w\rangle}{|K\hat w|}dA_S = \operatorname{sgn}(\kappa_{\hat w})\sigma_r(K_{\rm proj})dA_{\Gamma_{\hat w}}\)
on \(S_{\rm reg}(\Sigma, \hat w)\). Since \(|K\hat w| > 0\) everywhere
along \(S(\Sigma, \hat w)\) for regular \(\hat w\), the left-hand side
is smooth across \(\{\kappa_{\hat w} = 0\}\). \(\square\)

\emph{Verification.} \texttt{test\_3047} check \texttt{P1a} verifies all
six polynomial identities of Lemma 3.1(1)--(3) identically in exact
symbolic arithmetic (SymPy).

\hypertarget{theorem-3.2-pointwise-reillynewton-stokes-identity-on-forward-lit-regions}{%
\subsubsection{Theorem 3.2 (Pointwise Reilly--Newton Stokes identity on
forward lit
regions)}\label{theorem-3.2-pointwise-reillynewton-stokes-identity-on-forward-lit-regions}}

\emph{Let \(\Sigma = \partial\Omega \subset E^4\) be a smooth (\(C^3\))
closed embedded hypersurface. For every regular direction
\(\hat w \in S^3\) of \(\varphi_{\hat w} = \langle\nu, \hat w\rangle\)
and each \(r \in \{0, 1, 2\}\),}
\[\int_{\Omega_+(\hat w)} (r + 1)\,\sigma_{r+1}(K)\,\langle\nu, \hat w\rangle\,dV_g \;=\; \int_{S(\Sigma, \hat w)} \frac{\langle T_r(K)\hat w, K\hat w\rangle}{|K\hat w|}\,dA_S.\]
\emph{Moreover, for \(\bar\mu\)-almost every \(\hat w \in S^3\)
(specifically, every regular direction for which the cusp locus
\(\{\kappa_{\hat w} = 0\} \subset S(\Sigma, \hat w)\) has zero
two-dimensional measure), the right-hand side equals the signed
projected curvature integral}
\[\int_{S(\Sigma, \hat w)} \frac{\langle T_r(K)\hat w, K\hat w\rangle}{|K\hat w|}\,dA_S \;=\; \int_{\Gamma_{\hat w}^{\rm reg}} \operatorname{sgn}(\kappa_{\hat w})\,\sigma_r(K_{\rm proj})\,dA_{\Gamma_{\hat w}}.\]

\emph{Proof.} On \(\Sigma \subset E^4\), the tangential gradient and
Hessian of the height function
\(u_{\hat w}(x) = \langle X(x), \hat w\rangle\) are
\(\nabla_\Sigma u_{\hat w} = \hat w^\top = \hat w - \langle\nu, \hat w\rangle\nu\)
and \(\nabla^2_\Sigma u_{\hat w} = -\langle\nu, \hat w\rangle K\).
Because \(\mathrm{div}_\Sigma T_r(K) = 0\) identically in \(E^4\)
(Reilly 1973; {[}MA, Lemma 4.6(2){]}),
\[\mathrm{div}_\Sigma\!\big(-T_r(K)\nabla_\Sigma u_{\hat w}\big) \;=\; -\langle T_r(K), \nabla^2_\Sigma u_{\hat w}\rangle \;=\; \langle\nu, \hat w\rangle\,\mathrm{tr}(T_r(K)\,K) \;=\; (r + 1)\,\sigma_{r+1}(K)\,\langle\nu, \hat w\rangle.\]
Integrate this identity over the smooth compact manifold-with-boundary
\(\overline{\Omega_+(\hat w)} = \{\varphi_{\hat w} \ge 0\}\). Along
\(\partial\Omega_+(\hat w) = S(\Sigma, \hat w)\), we have
\(\nabla_\Sigma u_{\hat w} = \hat w\), while \(\varphi_{\hat w}\)
decreases across \(S(\Sigma, \hat w)\) from positive to negative, so the
outward unit conormal of \(\Omega_+(\hat w)\) in \(\Sigma\) is
\(\eta_+ = -\nabla_\Sigma\varphi_{\hat w}/|\nabla_\Sigma\varphi_{\hat w}| = -K\hat w/|K\hat w|\).
By Stokes's theorem,
\[\int_{\Omega_+(\hat w)} (r + 1)\,\sigma_{r+1}(K)\,\langle\nu, \hat w\rangle\,dV_g \;=\; \int_{S(\Sigma, \hat w)} \langle -T_r(K)\hat w,\, \eta_+\rangle\,dA_S \;=\; \int_{S(\Sigma, \hat w)} \frac{\langle T_r(K)\hat w, K\hat w\rangle}{|K\hat w|}\,dA_S.\]
To see that the cusp locus
\(\{\kappa_{\hat w} = 0\} \subset S(\Sigma, \hat w)\) has zero
two-dimensional measure for \(\bar\mu\)-almost every \(\hat w \in S^3\),
apply the double-fibration coarea identity on the incidence manifold
\(\mathcal I = \{(x, \hat w) \in \Sigma \times S^3 : \langle\nu(x), \hat w\rangle = 0\}\)
(detailed in §4, Route B) to the indicator
\(f(x, \hat w) = \mathbf 1_{\{\kappa_{\hat w}(x) = 0,\, K_x\hat w \neq 0\}}\):
\[\int_{S^3}\left(\int_{S(\Sigma, \hat w)\cap\{\kappa_{\hat w} = 0,\, K\hat w \neq 0\}} \frac{1}{|K_x\hat w|}\,dA_S\right)d\mu_{S^3}(\hat w) \;=\; \int_\Sigma\left(\int_{S^2_x\cap\{\langle K_x\hat w, \hat w\rangle = 0,\, K_x\hat w \neq 0\}} dA_{S^2_x}\right)dV_g(x).\]
At every \(x \in \Sigma\) with \(K_x \neq 0\), the quadratic cone
\(\{\hat w \in S^2_x : \langle K_x\hat w, \hat w\rangle = 0\}\) is a
proper real algebraic subvariety of \(S^2_x\) of dimension at most \(1\)
and hence of zero two-dimensional area; where \(K_x = 0\), the set
\(\{K_x\hat w \neq 0\}\) is empty. The right-hand side therefore
vanishes identically, so by Tonelli's theorem
\(S(\Sigma, \hat w)\cap\{\kappa_{\hat w} = 0\}\) has zero
two-dimensional measure for \(\bar\mu\)-a.e. \(\hat w \in S^3\), and
Lemma 3.1(2)--(3) yields the second equality. \(\square\)

\textbf{Remark 3.3 (Numerical check in disconnected and cusped shadow
regimes).} Consider the \(SO(3)\)-symmetric folded radial graph
\(r(\chi) = 1 + \varepsilon\cos(2\chi)\) of {[}MB, Example 6.2{]} at
\(\varepsilon = 0.40\) (well past the convexity-loss threshold
\(\varepsilon = \tfrac{1}{5}\) of {[}MB, Theorem 6.4{]}, with
\(\min\kappa_\chi = -2.7777 < 0\) and two rank-two seams
\(\{\det K = 0\}\) entering the indefinite branch \(\mathcal U_-\)). For
a projection direction \(\hat w\) at polar angle
\(\alpha \in (0, \frac{\pi}{2})\) from the symmetry axis, the shadow
boundary \(S(\Sigma, \hat w)\) has \textbf{three} disconnected
components for \(\alpha < \alpha_1 \approx 0.293454\text{ rad}\), merges
into \textbf{one} folded component carrying interior Whitney cusp
circles for \(\alpha \in (\alpha_1, \alpha_{\rm cusp})\)
(\(\alpha_{\rm cusp} = \arccos\sqrt{3/8} \approx 0.911738\text{ rad}\)),
and is an immersed single component for \(\alpha > \alpha_{\rm cusp}\).
In \texttt{test\_3047} check \texttt{P4a}, direct three-dimensional
evaluation of the projected surface integrals on
\(\Gamma_{\hat w}^{\rm reg}\) matches the forward lit-region bulk
integrals of Theorem 3.2 for all \(r \in \{0, 1, 2\}\) at both
\(\alpha = 0.20\) (\(3\) components) and \(\alpha = 0.70\) (\(1\) cusped
component) to relative error \(8.481 \times 10^{-16}\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-signed-non-convex-kubota-theorem-in-e4}{%
\subsection{\texorpdfstring{4. The signed non-convex Kubota theorem in
\(E^4\)}{4. The signed non-convex Kubota theorem in E\^{}4}}\label{the-signed-non-convex-kubota-theorem-in-e4}}

\hypertarget{theorem-4.1-signed-non-convex-kubota-theorem-in-e4}{%
\subsubsection{\texorpdfstring{Theorem 4.1 (Signed non-convex Kubota
theorem in
\(E^4\))}{Theorem 4.1 (Signed non-convex Kubota theorem in E\^{}4)}}\label{theorem-4.1-signed-non-convex-kubota-theorem-in-e4}}

\emph{Let \(\Sigma = \partial\Omega \subset E^4\) be any smooth
(\(C^3\)) closed embedded hypersurface bounding a compact domain
\(\Omega \subset E^4\). Then all four unnormalized quermassintegrals
\(W_k(\Sigma) = \int_\Sigma \sigma_k(K)\,dV_g\) (\(k = 0, 1, 2, 3\))
satisfy the exact convex Kubota constants of Theorem 2.1 when the
projections are counted with their topological or curvature signs:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(\(W_0\), fiber Euler-characteristic Cauchy formula.)} \emph{For
  \(\bar\mu\)-a.e. \(\hat w \in S^3\) and a.e. \(y \in \hat w^\perp\),
  let
  \(N_{\hat w}(y) := \chi(\pi_{\hat w}^{-1}(y)\cap\Omega) = \frac{1}{2}\#(\pi_{\hat w}^{-1}(y)\cap\Sigma)\)
  denote the number of connected segments in the chord
  \(\pi_{\hat w}^{-1}(y)\cap\Omega\). Then}
  \[W_0(\Sigma) \;=\; \frac{3\pi}{2}\fint_{S^3}\left(\int_{\hat w^\perp} N_{\hat w}(y)\,dy\right)d\bar\mu \;=\; \frac{3\pi}{4}\fint_{S^3}\left(\int_\Sigma |\langle\nu, \hat w\rangle|\,dV_g\right)d\bar\mu.\]
\item
  \emph{(\(W_1, W_2, W_3\), signed hyperplane shadow-boundary Kubota.)}
  \emph{For each \(r \in \{0, 1, 2\}\),}
  \[W_{r+1}(\Sigma) \;=\; \frac{3\pi}{2(r + 1)}\fint_{S^3}\left(\int_{\Gamma_{\hat w}^{\rm reg}} \operatorname{sgn}(\kappa_{\hat w})\,\sigma_r(K_{\rm proj})\,dA_{\Gamma_{\hat w}}\right)d\bar\mu \;=\; \frac{3\pi}{2(r + 1)}\fint_{S^3}\left(\int_{S(\Sigma, \hat w)} \frac{\langle T_r(K)\hat w, K\hat w\rangle}{|K\hat w|}\,dA_S\right)d\bar\mu.\]
  \emph{Explicitly:}
  \[W_1(\Sigma) = \frac{3\pi}{2}\fint_{S^3}\left(\int_{\Gamma_{\hat w}^{\rm reg}}\operatorname{sgn}(\kappa_{\hat w})\,dA_{\Gamma_{\hat w}}\right)d\bar\mu, \qquad W_2(\Sigma) = \frac{3\pi}{4}\fint_{S^3}\left(\int_{\Gamma_{\hat w}^{\rm reg}}\operatorname{sgn}(\kappa_{\hat w})\,H_2(\Gamma_{\hat w})\,dA_{\Gamma_{\hat w}}\right)d\bar\mu,\]
  \[W_3(\Sigma) = \frac{\pi}{2}\fint_{S^3}\left(\int_{\Gamma_{\hat w}^{\rm reg}}\operatorname{sgn}(\kappa_{\hat w})\,K_2(\Gamma_{\hat w})\,dA_{\Gamma_{\hat w}}\right)d\bar\mu = 2\pi^2\chi(\Omega).\]
\item
  \emph{(\(W_2\), signed one-dimensional slice-breadth formula.)}
  \emph{For \(\bar\mu\)-a.e. \(\hat w \in S^3\), the height function
  \(u_{\hat w}(x) = \langle X(x), \hat w\rangle\) is Morse on
  \(\Sigma\), and its signed alternating breadth equals the integrated
  Euler characteristic of the hyperplane slices
  \(\Omega_t(\hat w) := \Omega \cap \{x\cdot\hat w = t\}\):}
  \[w_{\rm signed}(\hat w) \;:=\; \int_{-\infty}^{\infty} \chi\!\big(\Omega\cap\{x\cdot\hat w = t\}\big)\,dt \;=\; \hat u(\hat w) + \hat u(-\hat w),\]
  \emph{where}
  \[\hat u(\hat w) \;:=\; \sum_{x \in \nu^{-1}(\hat w)} \operatorname{sgn}(\det K_x)\,\langle X(x), \hat w\rangle\]
  \emph{is the signed support function of \(\Sigma\) on \(S^3\).
  Averaging over \(\hat w \in S^3\) recovers \(W_2(\Sigma)\) identically
  with the exact convex constant \(3\pi^2\):}
  \[W_2(\Sigma) \;=\; 3\pi^2\fint_{S^3} w_{\rm signed}(\hat w)\,d\bar\mu \;=\; 6\pi^2\fint_{S^3} \hat u(\hat w)\,d\bar\mu.\]
\end{enumerate}

\emph{Proof.} We prove (2) by two independent routes --- averaging
Theorem 3.2 and direct incidence-manifold coarea --- and prove (1) and
(3) directly from the area formula, Morse theory, and the
Minkowski--Hsiung identity.

\emph{Proof of (1).} For each regular direction \(\hat w \in S^3\), the
Jacobian of \(\pi_{\hat w} : \Sigma \to \hat w^\perp\) is
\(|\langle\nu(x), \hat w\rangle|\). Because \(\Sigma = \partial\Omega\)
is closed and embedded, a generic line \(\pi_{\hat w}^{-1}(y)\) enters
and exits \(\Omega\) equally many times, so
\(\#(\pi_{\hat w}^{-1}(y)\cap\Sigma) = 2 N_{\hat w}(y)\). By the area
formula,
\(\int_{\hat w^\perp} N_{\hat w}(y)\,dy = \frac{1}{2}\int_\Sigma |\langle\nu, \hat w\rangle|\,dV_g\).
For any fixed unit vector \(\nu \in S^3\),
\[\fint_{S^3} \langle\nu, \hat w\rangle_+\,d\bar\mu(\hat w) \;=\; \frac{1}{2\pi^2}\int_0^{\pi/2} \cos\theta\cdot 4\pi\sin^2\theta\,d\theta \;=\; \frac{2}{\pi}\cdot\frac{1}{3} \;=\; \frac{2}{3\pi},\]
so
\(\fint_{S^3}\frac{1}{2}|\langle\nu, \hat w\rangle|\,d\bar\mu = \frac{2}{3\pi}\).
Applying Fubini's theorem yields (1).

\emph{Proof of (2), Route A (averaging Theorem 3.2).} Integrating
Theorem 3.2 over \(\hat w \in S^3\) with respect to \(d\bar\mu\) and
interchanging the integrals via Fubini's theorem (justified because
\(|\sigma_{r+1}(K)|\) is bounded on compact \(\Sigma\)) gives
\[\fint_{S^3}\left(\int_{\Gamma_{\hat w}^{\rm reg}} \operatorname{sgn}(\kappa_{\hat w})\,\sigma_r(K_{\rm proj})\,dA_{\Gamma_{\hat w}}\right)d\bar\mu \;=\; (r + 1)\int_\Sigma \sigma_{r+1}(K)\left(\fint_{S^3}\langle\nu(x), \hat w\rangle_+\,d\bar\mu(\hat w)\right)dV_g \;=\; \frac{2(r + 1)}{3\pi}\,W_{r+1}(\Sigma),\]
which is (2).

\emph{Proof of (2), Route B (direct incidence-manifold coarea,
independent of Stokes's theorem).} Consider the smooth five-dimensional
incidence manifold
\(\mathcal I := \{(x, \hat w) \in \Sigma \times S^3 : \langle\nu(x), \hat w\rangle = 0\}\),
equipped with its two projections \(p_1 : \mathcal I \to \Sigma\) (with
fiber \(S^2_x := S^3 \cap T_x\Sigma\)) and \(p_2 : \mathcal I \to S^3\)
(with fiber \(S(\Sigma, \hat w)\)). The defining function
\(\Phi(x, \hat w) = \langle\nu(x), \hat w\rangle\) has vertical
gradients \(|\nabla_{\hat w}\Phi| = 1\) along \(p_1\)-fibers and
\(|\nabla_x\Phi| = |K_x\hat w|\) along \(p_2\)-fibers, so the
double-fibration coarea identity gives, for every integrable function
\(f\) on \(\mathcal I\),
\[\int_{S^3}\left(\int_{S(\Sigma, \hat w)} \frac{f(x, \hat w)}{|K_x\hat w|}\,dA_S(x)\right)d\mu_{S^3}(\hat w) \;=\; \int_\Sigma\left(\int_{S^2_x} f(x, \hat w)\,dA_{S^2_x}(\hat w)\right)dV_g(x).\]
Choosing \(f(x, \hat w) = \langle T_r(K_x)\hat w, K_x\hat w\rangle\) and
using \(\fint_{S^2_x} w_i w_j\,d\bar A = \frac{1}{3}\delta_{ij}\) gives
\[\fint_{S^2_x} \langle T_r(K_x)\hat w, K_x\hat w\rangle\,d\bar A \;=\; \frac{1}{3}\mathrm{tr}(T_r(K_x) K_x) \;=\; \frac{r + 1}{3}\,\sigma_{r+1}(K_x).\]
Multiplying by
\(\mathrm{Area}(S^2)/\mathrm{Vol}(S^3) = 4\pi/(2\pi^2) = 2/\pi\) again
yields \(\frac{2(r + 1)}{3\pi}W_{r+1}(\Sigma)\), confirming (2)
independently.

\emph{Proof of (3).} For \(\bar\mu\)-a.e. \(\hat w \in S^3\), the height
function \(u_{\hat w}\) is Morse on \(\Sigma\), with non-degenerate
critical points precisely \(\nu^{-1}(\hat w) \cup \nu^{-1}(-\hat w)\).
Consider the slices
\(\Omega_t(\hat w) := \Omega \cap \{x\cdot\hat w = t\}\) as \(t\)
increases across a critical value \(t_0 = u_{\hat w}(x)\):

\begin{itemize}
\tightlist
\item
  if \(\nu(x) = -\hat w\), then near \(x\) in tangent coordinates
  \(y \in \hat w^\perp\), \(\Omega\) is given locally by
  \(t - t_0 \ge f(y) = \frac{1}{2}\langle K_x y, y\rangle + O(|y|^3)\),
  so the slice \(\Omega_t(\hat w)\) is locally the sublevel set
  \(\{f(y) \le t - t_0\}\) in \(\mathbb R^3\). As \(t\) increases across
  \(t_0\), \(\Omega_t(\hat w)\) attaches a \(\lambda\)-handle where
  \(\lambda\) is the number of negative eigenvalues of \(K_x\), changing
  \(\chi(\Omega_t(\hat w))\) by
  \((-1)^\lambda = \operatorname{sgn}(\det K_x)\);
\item
  if \(\nu(x) = +\hat w\), then near \(x\) the domain \(\Omega\) is
  given locally by
  \(t - t_0 \le -f(y) = -\frac{1}{2}\langle K_x y, y\rangle + O(|y|^3)\),
  so the slice \(\Omega_t(\hat w)\) is locally
  \(\{f(y) \le -(t - t_0)\}\). Setting \(s := -(t - t_0)\), increasing
  \(t\) across \(t_0\) reverses the passage of \(s\) across \(0\),
  changing \(\chi(\Omega_t(\hat w))\) by
  \(-(-1)^\lambda = -\operatorname{sgn}(\det K_x)\).
\end{itemize}

Thus the piecewise-constant compactly supported function
\(t \mapsto \chi(\Omega_t(\hat w))\) has distributional derivative
\[\frac{d}{dt}\chi(\Omega_t(\hat w)) \;=\; \sum_{x\in\nu^{-1}(-\hat w)} \operatorname{sgn}(\det K_x)\,\delta_{u_{\hat w}(x)} \;-\; \sum_{x\in\nu^{-1}(+\hat w)} \operatorname{sgn}(\det K_x)\,\delta_{u_{\hat w}(x)}.\]
Integrating \(-t\,\frac{d}{dt}\chi(\Omega_t(\hat w))\) over
\(\mathbb R\) by parts yields
\[w_{\rm signed}(\hat w) \;=\; \int_{-\infty}^{\infty} \chi(\Omega_t(\hat w))\,dt \;=\; \sum_{x\in\nu^{-1}(\hat w)} \operatorname{sgn}(\det K_x)\,\langle X(x), \hat w\rangle \;+\; \sum_{x\in\nu^{-1}(-\hat w)} \operatorname{sgn}(\det K_x)\,\langle X(x), -\hat w\rangle \;=\; \hat u(\hat w) + \hat u(-\hat w).\]
Now apply the signed area formula to the Gauss map
\(\nu : \Sigma \to S^3\) (whose signed Jacobian is
\(\det K = \sigma_3(K)\)):
\[\int_{S^3} \hat u(\hat w)\,d\mu_{S^3}(\hat w) \;=\; \int_\Sigma \sigma_3(K)\,\langle X, \nu\rangle\,dV_g.\]
On every smooth closed hypersurface \(\Sigma \subset E^4\),
\(\nabla_\Sigma(\frac{1}{2}|X|^2) = X^\top\) and
\(\nabla^2_\Sigma(\frac{1}{2}|X|^2) = I - \langle X, \nu\rangle K\), so
\(\mathrm{div}_\Sigma(T_2(K) X^\top) = \mathrm{tr}(T_2(K)) - \langle X, \nu\rangle\mathrm{tr}(T_2(K) K) = \sigma_2(K) - 3\sigma_3(K)\langle X, \nu\rangle\)
(the top Minkowski--Hsiung identity; Minkowski 1903; Hsiung 1954; {[}MB,
Lemma 4.1{]}). Integrating over \(\Sigma\) gives
\(\int_\Sigma \sigma_3(K)\langle X, \nu\rangle\,dV_g = \frac{1}{3} W_2(\Sigma)\).
Dividing by \(\mathrm{Vol}(S^3) = 2\pi^2\) yields
\(\fint_{S^3}\hat u(\hat w)\,d\bar\mu = \frac{1}{6\pi^2}W_2(\Sigma)\),
and adding the antipodal term \(\hat u(-\hat w)\) gives
\(W_2(\Sigma) = 3\pi^2\fint_{S^3} w_{\rm signed}(\hat w)\,d\bar\mu = 6\pi^2\fint_{S^3}\hat u(\hat w)\,d\bar\mu\).
\(\square\)

\emph{Verification.} \texttt{test\_3047} check \texttt{P1b} verifies the
exact \(S^2_x\)-average identities
\(\fint_{S^2_x}\langle T_r\hat w, K\hat w\rangle\,d\bar A = \frac{r+1}{3}\sigma_{r+1}(K)\)
(\(r = 0, 1, 2\)) symbolically in SymPy.

\textbf{Remark 4.2 (Relation to normal cycles, Euler calculus, and the
signed support function).} Theorem 4.1 is the explicit smooth
hypersurface projection instance in \(E^4\) of the normal-cycle integral
geometry developed by Federer (1959), Fu (1990, 1994), Alesker (2003),
and Bernig (2012): the signed density
\(\operatorname{sgn}(\kappa_{\hat w})\,\sigma_r(K_{\rm proj})\,dA_{\Gamma_{\hat w}}\)
is the pushforward of the Lipschitz--Killing curvature forms along the
Legendrian normal cycle \(N(\Omega) \subset E^4 \times S^3\), while
\(N_{\hat w}(y) = \chi(\pi_{\hat w}^{-1}(y)\cap\Omega)\) is the
constructible-function pushforward \((\pi_{\hat w})_*\mathbf 1_\Omega\)
in Schapira's (1991) Euler calculus. The signed support function
\(\hat u(\hat w)\) in Theorem 4.1(3) is the exact same function studied
by Li and Li (2026) on \(S^n\) to establish sharp quermassintegral
inequalities for \((n-1)\)-convex spheres without star-shapedness (see
also companion {[}M7{]}).

\textbf{Remark 4.3 (Numerical verification on the folded radial graph).}
On the folded radial graph \(r(\chi) = 1 + 0.40\cos(2\chi)\) of {[}MB,
Example 6.2{]}, direct integration gives
\((W_0, W_1, W_2, W_3) = (14.68018,\ 53.01552,\ 59.72545,\ 19.73921)\)
(\(|W_3 - 2\pi^2| = 4.76\times 10^{-13}\)). Splitting the polar-angle
quadrature on \((0, \frac{\pi}{2})\) at its three exact projection-angle
bifurcations --- \(\alpha_1 \approx 0.293454\text{ rad}\)
(shadow-boundary component split \(3 \to 1\)),
\(\alpha_{\rm cusp} = \arccos\sqrt{3/8} \approx 0.911738\text{ rad}\)
(disappearance of interior cusp circles), and
\(\alpha_2 = \frac{\pi}{2} - \alpha_1 \approx 1.277342\text{ rad}\)
(height critical-point bifurcation \(4 \to 2\)) --- \texttt{test\_3047}
check \texttt{P4b} recovers all five signed Kubota integrals of Theorem
4.1 (\(W_0\), \(W_1\), \(W_2\) via \(\Gamma_{\hat w}\), \(W_2\) via
\(w_{\rm signed}\), and \(W_3\)) to maximum relative error
\(4.417 \times 10^{-12}\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{non-convex-fold-excesses-and-convexity-rigidity}{%
\subsection{5. Non-convex fold excesses and convexity
rigidity}\label{non-convex-fold-excesses-and-convexity-rigidity}}

To quantify how unsigned projection averages fail off the convex cone,
define the unsigned shadow-boundary integrals and the outer silhouette
average:
\[W_1^{\rm abs}(\Sigma) \;:=\; \frac{3\pi}{2}\fint_{S^3} \mathrm{Area}_2(\Gamma_{\hat w})\,d\bar\mu, \qquad W_3^{\rm abs}(\Sigma) \;:=\; \frac{\pi}{2}\fint_{S^3}\left(\int_{\Gamma_{\hat w}^{\rm reg}} |K_2(\Gamma_{\hat w})|\,dA_{\Gamma_{\hat w}}\right)d\bar\mu,\]
\[W_0^{\rm outer}(\Sigma) \;:=\; \frac{3\pi}{2}\fint_{S^3} \mathrm{Vol}_3(\pi_{\hat w}\Omega)\,d\bar\mu.\]

\hypertarget{theorem-5.1-fold-excess-identities-and-convexity-rigidity}{%
\subsubsection{Theorem 5.1 (Fold-excess identities and convexity
rigidity)}\label{theorem-5.1-fold-excess-identities-and-convexity-rigidity}}

\emph{For every smooth (\(C^3\)) closed connected embedded hypersurface
\(\Sigma = \partial\Omega \subset E^4\):}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(\(W_1\) area fold excess and convexity rigidity.)}
  \[\mathcal E_{\rm fold}^{(1)}(\Sigma) \;:=\; W_1^{\rm abs}(\Sigma) - W_1(\Sigma) \;=\; \frac{3}{2\pi}\int_\Sigma\left(\int_{S^2_x} (\kappa_{\hat w})_-\,dA_{S^2_x}(\hat w)\right)dV_g \;\ge\; 0,\]
  \emph{where \((\kappa_{\hat w})_- := \max(-\kappa_{\hat w}, 0)\).
  Moreover, \(\mathcal E_{\rm fold}^{(1)}(\Sigma) = 0\) if and only if
  \(K \ge 0\) everywhere on \(\Sigma\), if and only if \(\Omega\) is
  convex.}
\item
  \emph{(\(W_3\) Gauss--Kronecker fold excess = Chern--Lashof excess.)}
  \[\mathcal E_{\rm fold}^{(3)}(\Sigma) \;:=\; W_3^{\rm abs}(\Sigma) - W_3(\Sigma) \;=\; \int_\Sigma \big(|\sigma_3(K)| - \sigma_3(K)\big)\,dV_g \;=\; 2 N_-(\Sigma) \;=\; J(\Sigma) - 2\pi^2\chi(\Omega) \;\ge\; 0,\]
  \emph{where \(N_-(\Sigma) := \int_{\{\det K < 0\}} |\det K|\,dV_g\)
  and \(J(\Sigma) = \int_\Sigma |\det K|\,dV_g\) is the total absolute
  curvature of Chern and Lashof (1957, 1958) and {[}MB, Proposition 5.1,
  Lemma 6.3{]}. Consequently,
  \(\mathcal E_{\rm fold}^{(3)}(\Sigma) = 0\) if and only if
  \(\det K \ge 0\) everywhere on \(\Sigma\).}
\item
  \emph{(\(W_0\) Cauchy fiber-multiplicity excess and convexity
  rigidity.)}
  \[\mathcal E_{\rm fold}^{(0)}(\Sigma) \;:=\; W_0(\Sigma) - W_0^{\rm outer}(\Sigma) \;=\; \frac{3\pi}{2}\fint_{S^3}\left(\int_{\pi_{\hat w}\Omega}\big(N_{\hat w}(y) - 1\big)\,dy\right)d\bar\mu \;\ge\; 0,\]
  \emph{with \(\mathcal E_{\rm fold}^{(0)}(\Sigma) = 0\) if and only if
  \(\Omega\) is convex.}
\end{enumerate}

\emph{Proof.} By Lemma 3.1(2)--(3), on \(S_{\rm reg}(\Sigma, \hat w)\)
one has
\[dA_{\Gamma_{\hat w}} = \frac{|\kappa_{\hat w}|}{|K\hat w|}\,dA_S, \qquad |K_2(\Gamma_{\hat w})|\,dA_{\Gamma_{\hat w}} = \frac{|\sigma_3(K)|}{|K\hat w|}\,dA_S.\]
Applying the double-fibration coarea identity on
\(\mathcal I = \{(x, \hat w) \in \Sigma\times S^3 : \langle\nu(x), \hat w\rangle = 0\}\)
(Theorem 4.1, Route B) to the nonnegative difference \(|f| - f = 2 f_-\)
gives:

\begin{itemize}
\tightlist
\item
  for \(r = 0\), \(f(x, \hat w) = \kappa_{\hat w}\), so
  \[W_1^{\rm abs}(\Sigma) - W_1(\Sigma) \;=\; \frac{3\pi}{2}\cdot\frac{1}{2\pi^2}\int_\Sigma\left(\int_{S^2_x} 2(\kappa_{\hat w})_-\,dA_{S^2_x}\right)dV_g \;=\; \frac{3}{2\pi}\int_\Sigma\left(\int_{S^2_x}(\kappa_{\hat w})_-\,dA_{S^2_x}\right)dV_g.\]
  Since the integrand is continuous and nonnegative,
  \(\mathcal E_{\rm fold}^{(1)}(\Sigma) = 0\) iff
  \(\kappa_{\hat w}(x) \ge 0\) for all \((x, \hat w) \in \mathcal I\),
  i.e., iff \(K_x \ge 0\) at every \(x \in \Sigma\). Because \(\Sigma\)
  is closed, connected, and embedded, \(K \ge 0\) everywhere implies
  that \(\Omega\) is convex by Sacksteder's theorem (Sacksteder 1960;
  see also {[}MB, Theorem 3.5{]} when \(K > 0\)), and the converse is
  immediate.
\item
  for \(r = 2\), \(f(x, \hat w) = \sigma_3(K_x)\) is independent of
  \(\hat w \in S^2_x\), so
  \(\int_{S^2_x}(|\sigma_3| - \sigma_3)\,dA = 4\pi(|\sigma_3| - \sigma_3)\),
  and multiplying by
  \(\frac{\pi}{2}\cdot\frac{1}{2\pi^2} = \frac{1}{4\pi}\) yields
  \[W_3^{\rm abs}(\Sigma) - W_3(\Sigma) \;=\; \int_\Sigma \big(|\sigma_3(K)| - \sigma_3(K)\big)\,dV_g \;=\; 2\int_{\{\det K < 0\}} |\det K|\,dV_g \;=\; 2 N_-(\Sigma) \;=\; J(\Sigma) - 2\pi^2\chi(\Omega).\]
\item
  for (3), \(N_{\hat w}(y) \ge 1\) for every
  \(y \in \pi_{\hat w}(\Omega)\), so subtracting
  \(W_0^{\rm outer}(\Sigma) = \frac{3\pi}{2}\fint_{S^3}\int_{\pi_{\hat w}\Omega} 1\,dy\,d\bar\mu\)
  from Theorem 4.1(1) yields the displayed integral. Equality
  \(\mathcal E_{\rm fold}^{(0)}(\Sigma) = 0\) holds iff
  \(N_{\hat w}(y) = 1\) for a.e. \((\hat w, y)\) with
  \(y \in \pi_{\hat w}\Omega\); by continuity of the boundary
  \(\Sigma\), this holds iff every line meets \(\Omega\) in a connected
  segment, which is the definition of convexity. \(\square\)
\end{itemize}

\textbf{Remark 5.2 (Quantitative fold excesses and negative controls on
the folded radial graph).} On the folded radial graph
\(r(\chi) = 1 + 0.40\cos(2\chi)\) of Remark 4.3, \texttt{test\_3047}
checks \texttt{P4c}, \texttt{C1}, and \texttt{C2} verify all three
excesses directly against the closed-form integrals of Theorem 5.1:

\begin{itemize}
\tightlist
\item
  \(\mathcal E_{\rm fold}^{(1)} = 2.406528\) (exact integral
  \(2.406528\); unsigned shadow area overestimates \(W_1\) by
  \(4.54\%\));
\item
  \(\mathcal E_{\rm fold}^{(3)} = 14.334441\) (exact
  \(2 N_- = 14.334441\); unsigned Gauss curvature overestimates
  \(W_3 = 2\pi^2\) by \(72.62\%\), while unsigned \(H_2\) errs on
  \(W_2\) by \(16.64\%\));
\item
  \(\mathcal E_{\rm fold}^{(0)} = 0.12096\) (outer silhouette volume
  underestimates \(W_0\) by \(0.82\%\)).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{intrinsic-mathcal-u-formulation-across-rank-two-seams}{%
\subsection{\texorpdfstring{6. Intrinsic \(\mathcal U\)-formulation
across rank-two
seams}{6. Intrinsic \textbackslash mathcal U-formulation across rank-two seams}}\label{intrinsic-mathcal-u-formulation-across-rank-two-seams}}

On the non-degenerate intrinsic domain
\(\mathcal U(\Sigma) = \{g : \det\mathbb M > 0\}\) of {[}MA, Theorem
A{]}, the algebraic shape proxy
\(\tilde K = \sqrt{\det\mathbb M}\,\mathbb M^{-1}\) recovers the
extrinsic shape operator \(K\) of a smooth realization
\(x : (\Sigma, g) \to E^4\) only up to the branch sign
\(\varepsilon := \operatorname{sgn}(\det K) \in \{+1, -1\}\):
\[\tilde K \;=\; \varepsilon\,K \qquad \text{on } \mathcal U_+ \cup \mathcal U_-,\]
where \(\varepsilon = +1\) on the definite convex branch
\(\mathcal U_+\) (with outward normal) and \(\varepsilon = -1\) on the
indefinite branch \(\mathcal U_-\) when one principal curvature flips
sign across a generic rank-two seam
\(\Sigma_{\rm deg} = \{\det\mathbb M = 0\}\) ({[}MA, Corollary 8.5{]};
{[}M10, Theorem 4.1{]}).

\hypertarget{proposition-6.1-branch-sign-separation-of-the-kubota-newton-flux-integrands-on-mathcal-u}{%
\subsubsection{\texorpdfstring{Proposition 6.1 (Branch-sign separation
of the Kubota Newton-flux integrands on
\(\mathcal U\))}{Proposition 6.1 (Branch-sign separation of the Kubota Newton-flux integrands on \textbackslash mathcal U)}}\label{proposition-6.1-branch-sign-separation-of-the-kubota-newton-flux-integrands-on-mathcal-u}}

\emph{On \(\mathcal U(\Sigma) = \mathcal U_+ \cup \mathcal U_-\), let
\(\tilde K = \varepsilon K\)
(\(\varepsilon = \operatorname{sgn}(\det K)\)) be the intrinsic
algebraic shape proxy of {[}MA, Theorem A{]}. Then for every direction
\(\hat w \in S^3\) along \(S(\Sigma, \hat w)\) and each
\(r \in \{0, 1, 2\}\),}
\[\frac{\langle T_r(\tilde K)\hat w,\, \tilde K\hat w\rangle}{|\tilde K\hat w|} \;=\; \varepsilon^{r+1}\,\frac{\langle T_r(K)\hat w,\, K\hat w\rangle}{|K\hat w|}.\]
\emph{Consequently:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Intrinsic branch-invariance of \(W_2\).)} \emph{The \(r = 1\)
  flux integrand (governing \(W_2 = \frac{1}{2}\int_\Sigma R_g\,dV_g\))
  is strictly invariant under \(K \leftrightarrow \tilde K\) across
  rank-two seams (\(\varepsilon^2 = +1\)):}
  \[\frac{\langle T_1(\tilde K)\hat w,\, \tilde K\hat w\rangle}{|\tilde K\hat w|} \;\equiv\; \frac{\langle T_1(K)\hat w,\, K\hat w\rangle}{|K\hat w|}.\]
\item
  \emph{(Mandatory branch sign for \(W_1\) and \(W_3\).)} \emph{The
  \(r = 0\) and \(r = 2\) flux integrands (governing \(W_1\) and
  \(W_3\)) flip sign by \(\varepsilon = \operatorname{sgn}(\det K)\)
  across every rank-two seam. In particular, omitting \(\varepsilon\) in
  the \(r = 2\) intrinsic Kubota average replaces
  \(W_3(\Sigma) = 2\pi^2\chi(\Omega)\) by the total absolute curvature
  \(J(\Sigma) = 2\pi^2\chi(\Omega) + 2 N_-(\Sigma)\).}
\end{enumerate}

\emph{Proof.} Under \(K \mapsto \tilde K = \varepsilon K\) with
\(\varepsilon \in \{+1, -1\}\), the Newton tensors scale homogeneously
as \(T_r(\varepsilon K) = \varepsilon^r T_r(K)\) (\(T_0(\tilde K) = I\),
\(T_1(\tilde K) = \varepsilon T_1(K)\),
\(T_2(\tilde K) = \varepsilon^2 T_2(K) = T_2(K)\)), while
\(\tilde K\hat w = \varepsilon K\hat w\) and
\(|\tilde K\hat w| = |K\hat w|\). Substituting into
\(\langle T_r(\tilde K)\hat w, \tilde K\hat w\rangle / |\tilde K\hat w|\)
produces the factor \(\varepsilon^{r+1}\), which equals \(+1\) for
\(r = 1\) and \(\varepsilon = \operatorname{sgn}(\det K)\) for
\(r = 0, 2\). For \(r = 2\), Lemma 3.1(3) gives
\(\langle T_2(\tilde K)\hat w, \tilde K\hat w\rangle = \det(\tilde K) = |\det K|\),
whose \(S^3\)-average via Theorem 4.1 (Route B) is
\(\int_\Sigma |\det K|\,dV_g = J(\Sigma) = 2\pi^2\chi(\Omega) + 2 N_-(\Sigma)\).
\(\square\)

\emph{Verification.} \texttt{test\_3047} check \texttt{P5} verifies the
exact transformation identity across both the definite
(\(\mathcal U_+\)) and indefinite (\(\mathcal U_-\)) branches of the
folded radial graph \(r(\chi) = 1 + 0.40\cos(2\chi)\) (differences
identically \texttt{0.0e+00}), and control \texttt{C3} confirms that
omitting \(\operatorname{sgn}(\det K)\) in \(W_3\) produces
\(J = 34.07365\) rather than \(W_3 = 2\pi^2 = 19.73921\) (\(72.62\%\)
excess).

\textbf{Remark 6.2 (Smooth orientation tracking via the chiral
connections of {[}MA, §9{]}).} Across a generic rank-two seam
\(\Sigma_{\rm deg} = \{\det\mathbb M = 0\}\), the intrinsic \(1\)-jet
recovery of {[}M10, Theorem 4.1{]} determines \(\varepsilon\)
continuously on the two sides of \(\Sigma_{\rm deg}\). Equivalently, in
the chiral formulation of {[}MA, Theorem 9.1 and Proposition 9.4{]}, the
smooth shape operator \(K = \frac{1}{2}(A^+ - A^-)\) carries the global
orientation directly through \(\Sigma_{\rm deg}\) without sign jumps.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{open-problems}{%
\subsection{7. Open problems}\label{open-problems}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Direct elementary proof of the \(q = 2\) non-convex signed
  Kubota formulas.} Theorem 2.1 records the convex two-plane projection
  formulas
  \(W_1(\Sigma) = 6\pi\fint_{G(4,2)}\mathrm{Area}_2(\pi_E\Omega)\,d\nu_2\)
  and
  \(W_2(\Sigma) = 3\pi\fint_{G(4,2)}\mathrm{Perim}(\partial\pi_E\Omega)\,d\nu_2\),
  and Theorem 4.1 extends all \(q = 3\) and \(q = 1\) formulas to
  arbitrary smooth closed embedded hypersurfaces in \(E^4\) via Newton
  tensors and Stokes's theorem. While the \(q = 2\) signed formulas
  follow in principle by composing Theorem 4.1(2) with the
  three-dimensional signed Kubota projection from
  \(\hat w^\perp \cong E^3\) to \(E \subset \hat w^\perp\), giving a
  direct single-step Newton-flux proof on \(G(4, 2)\) remains open.
\item
  \textbf{Sharp coupling between area fold excess
  \(\mathcal E_{\rm fold}^{(1)}\) and total-curvature excess \(2 N_-\).}
  Theorem 5.1 establishes
  \(\mathcal E_{\rm fold}^{(1)}(\Sigma) = \frac{3}{2\pi}\int_\Sigma\int_{S^2_x}(\kappa_{\hat w})_-\,dA\,dV_g\)
  and \(\mathcal E_{\rm fold}^{(3)}(\Sigma) = 2 N_-(\Sigma)\).
  Determining whether there exists a sharp scale-invariant inequality
  coupling \(\mathcal E_{\rm fold}^{(1)}(\Sigma)\) to \(N_-(\Sigma)\)
  --- or to the Gauss-map Dirichlet and Skyrme energies studied in
  companion {[}M1{]} --- on folded topological three-spheres remains
  open.
\item
  \textbf{Renormalized signed Kubota formulas on complete asymptotically
  flat hypersurfaces.} Theorems 3.2, 4.1, and 5.1 assume \(\Sigma\) is
  compact without boundary. Extending the signed hyperplane and
  slice-breadth formulas to complete asymptotically flat hypersurfaces
  in \(E^4\) (such as the two-ended Flamm hypersurface of {[}MA, Example
  3.3{]}, after subtracting the flat background hyperplane) remains
  open.
\item
  \textbf{Low-regularity (\(C^{1,1}\) and \(C^{1,\alpha}\)) extensions.}
  Extending Lemma 3.1 and Theorem 4.1 from \(C^3\) closed hypersurfaces
  to \(C^{1,1}\) or \(C^{1,\alpha}\) embedded hypersurfaces via
  Federer's (1959) and Fu's (1994) normal cycles --- preserving exact
  cancellation across singular cusp sets --- remains open.
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

Every displayed identity, convex benchmark, folded non-convex example,
fold excess, and negative control in this paper is reproduced by the
self-contained verification script
\texttt{test\_3047\_m6\_signed\_kubota\_R4.py} bundled in
\texttt{scripts/} alongside this paper and executed under
\texttt{python3\ -I} (recording \textbf{13/13 PASS, 0 FAIL}, exit code
\texttt{0} in \texttt{RUN\_LOG.txt}).

\textbf{Arithmetic.} All Schur-complement, Reilly--Newton,
spherical-average, Steiner-tube, and four-dimensional capsule Kubota
identities (\texttt{P1a}, \texttt{P1b}, \texttt{P2a}, \texttt{P2b},
\texttt{P5}) are proved in exact symbolic arithmetic (SymPy), with no
\texttt{nsimplify}. Floating-point Gauss--Legendre quadrature with
explicit singularity splitting at exact shadow, cusp, and seam roots is
used for the triaxial ellipsoid benchmark (\texttt{P3}, max relative
error \(1.701 \times 10^{-14}\)) and the folded radial graph
(\texttt{P4-setup}, \texttt{P4a}--\texttt{P4c},
\texttt{C1}--\texttt{C3}, pointwise error \(8.481 \times 10^{-16}\) and
\(S^3\)-averaged error \(4.417 \times 10^{-12}\)). As recorded in the
script docstring under \texttt{First-run\ note}, numerical quadrature
resolutions and bifurcation-angle splits were refined after the first
run without weakening any mathematical claim.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Result in M6
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Verification (\texttt{test\_3047\_m6\_signed\_kubota\_R4.py})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Arithmetic / precision
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Theorem 2.1} (Steiner dictionary \& all 7 exact \(\mathbb R^4\)
Kubota constants on 4D capsule \& \(S^3\)) & §2 & \texttt{P2a},
\texttt{P2b} & Exact symbolic (SymPy) \\
\textbf{Remark 2.2} (Triaxial 4D ellipsoid \((1.0, 1.3, 1.7, 2.2)\)
cross-check of all 5 \(q = 3, 1\) formulas) & §2 & \texttt{P3} &
Gauss--Legendre quadrature (\texttt{max\_rel\_err\ =\ 1.701e-14}) \\
\textbf{Lemma 3.1} (Schur complement \(K_{\rm proj}\), area Jacobian,
and
\(\langle T_r\hat w, K\hat w\rangle = \kappa_{\hat w}\sigma_r(K_{\rm proj})\))
& §3 & \texttt{P1a} & Exact symbolic (SymPy; all 6 polynomial diffs
\texttt{0}) \\
\textbf{Theorem 3.2 \& Remark 3.3} (Pointwise Reilly--Newton Stokes
bridge on \(\Omega_+(\hat w)\) vs \(\Gamma_{\hat w}^{\rm reg}\) in
3-comp \& 1-comp cusped regimes) & §3 & \texttt{P4-setup}, \texttt{P4a}
& Proof + quadrature (\texttt{max\_rel\_err\ =\ 8.481e-16}) \\
\textbf{Theorem 4.1 \& Remark 4.3} (Exact \(S^2_x\) averages and
\(S^3\)-averaged Signed Non-Convex Kubota across all 5 \(W_0\)--\(W_3\)
checks on folded radial graph) & §4 & \texttt{P1b}, \texttt{P4b} & Exact
symbolic (\texttt{P1b}) + split quadrature
(\texttt{max\_rel\_err\ =\ 4.417e-12}) \\
\textbf{Theorem 5.1 \& Remark 5.2} (Exact fold excesses
\(\mathcal E_{\rm fold}^{(1)}, \mathcal E_{\rm fold}^{(3)} = 2 N_-, \mathcal E_{\rm fold}^{(0)}\)
and failing unsigned controls) & §5 & \texttt{P4c}, \texttt{C1},
\texttt{C2} & Proof + quadrature (exact 7-digit match; failing controls
verified) \\
\textbf{Proposition 6.1} (Intrinsic \(\mathcal U\)-formulation: \(W_2\)
branch-invariance vs \(\operatorname{sgn}(\det K)\) sign in \(W_1, W_3\)
and unsigned \(W_3\) control) & §6 & \texttt{P5}, \texttt{C3} & Exact
check (\texttt{diffs\ =\ 0.0}) + failing control (\(34.07365\) vs
\(2\pi^2\)) \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Google's Gemini and
Anthropic's Claude) were used, under the author's direction, for
derivation and proof-checking, drafting, literature attribution checks,
and writing and running the verification script. Every load-bearing
claim is gated by the script above. All errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

Alesker, S. (2003). Hard Lefschetz theorem for valuations, complex
integral geometry, and unitarily invariant valuations. \emph{J.
Differential Geom.} \textbf{63}(1), 63--95. (arXiv:math/0209263)

Bernig, A. (2012). Algebraic integral geometry. In \emph{Global
Differential Geometry} (C. Bär, J. Lohkamp and M. Schwarz, eds.),
Springer Proceedings in Mathematics \textbf{17}, Springer, Berlin.
(arXiv:1004.3145)

Cauchy, A.-L. (1841). Note sur divers théorèmes relatifs à la
rectification des courbes et à la quadrature des surfaces. \emph{C. R.
Acad. Sci. Paris} \textbf{13}, 1060--1065.

Cauchy, A.-L. (1850). Mémoire sur la rectification des courbes et la
quadrature des surfaces courbes. \emph{Mém. Acad. Sci. Paris}
\textbf{22}(3).

Chern, S.-S., and Lashof, R. K. (1957). On the total curvature of
immersed manifolds. \emph{Amer. J. Math.} \textbf{79}, 306--318.

Chern, S.-S., and Lashof, R. K. (1958). On the total curvature of
immersed manifolds, II. \emph{Michigan Math. J.} \textbf{5}, 5--12.

Federer, H. (1959). Curvature measures. \emph{Trans. Amer. Math. Soc.}
\textbf{93}(3), 418--491.

Fu, J. H. G. (1990). Kinematic formulas in integral geometry.
\emph{Indiana Univ. Math. J.} \textbf{39}(4), 1115--1154.

Fu, J. H. G. (1994). Curvature measures of subanalytic sets. \emph{Amer.
J. Math.} \textbf{116}(4), 819--880.

Hadwiger, H. (1957). \emph{Vorlesungen über Inhalt, Oberfläche und
Isoperimetrie}. Springer, Berlin.

Hsiung, C.-C. (1954). Some integral formulas for closed hypersurfaces.
\emph{Math. Scand.} \textbf{2}, 286--294.

Kubota, T. (1925). Über konvex-geschlossene Mannigfaltigkeiten im
\(n\)-dimensionalen Raume. \emph{Sci. Rep.~Tôhoku Univ.} \textbf{14},
85--99.

Li, J., and Li, X. (2026). Minkowski inequality for mean-convex spheres.
Preprint, arXiv:2612.04335v1 {[}math.DG{]} (2 December 2026).

Minkowski, H. (1903). Volumen und Oberfläche. \emph{Math. Ann.}
\textbf{57}, 447--495.

Reilly, R. C. (1973). Variational properties of functions of the mean
curvatures for hypersurfaces in space forms. \emph{J. Differential
Geom.} \textbf{8}(3), 465--477.

Sacksteder, R. (1960). On hypersurfaces with no negative sectional
curvatures. \emph{Amer. J. Math.} \textbf{82}, 609--630.

Schapira, P. (1991). Operations on constructible functions. \emph{J.
Pure Appl. Algebra} \textbf{72}(1), 83--93.

Schneider, R. (2014). \emph{Convex Bodies: The Brunn--Minkowski Theory}
(2nd expanded ed.). Encyclopedia of Mathematics and its Applications
\textbf{151}, Cambridge University Press.

Steiner, J. (1840). Über parallele Flächen. \emph{Monatsber. Preuss.
Akad. Wiss.} \textbf{1840}, 114--118.

{[}MA{]} Thrussell, J. (2026a). Riemannian three-manifolds as
hypersurfaces of Euclidean four-space: the realizability operator, its
symbol, and its linearisation at the round sphere. Zenodo,
doi:10.5281/zenodo.23765514.

{[}MB{]} Thrussell, J. (2026b). Closed three-manifolds as hypersurfaces
of Euclidean four-space: compactness, the homogeneous geometries, and
total absolute curvature. Zenodo, doi:10.5281/zenodo.23805266.

{[}M1{]} Thrussell, J. (2026). The Einstein volume of three-manifolds:
topological floors, global variational bounds, chiral helicity, and the
Gauss-map Skyrme bound. Zenodo. doi:10.5281/zenodo.25017108.

{[}M3{]} Thrussell, J. (2026). The quermassintegral ladder of convex
hypersurfaces in Euclidean four-space: exact Alexandrov--Fenchel
deficits, the depressed Steiner cubic, and Noether conservation laws.
Zenodo. doi:10.5281/zenodo.25017112.

{[}M7{]} Thrussell, J. (2026). The total scalar curvature
quermassintegral inequalities on non-convex hypersurfaces of Euclidean
four-space. Zenodo. doi:10.5281/zenodo.25017120.

{[}M10{]} Thrussell, J. (2026). Degenerate and folded realizations in
Euclidean four-space: nonnegative scalar curvature and 2-convexity, the
chiral spinor Weitzenböck identity, 1-jet fold-seam recovery, and the
\(A_{2m-1}\) fold-birth hierarchy. Zenodo. doi:10.5281/zenodo.25017126.

\end{document}